\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,tikz}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\hypersetup{pdftitle={Equality and symmetry breaking in a planar octagon family},pdfauthor={Robert Barritz}}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\Cstar}{C_*}
\newcommand{\Nrm}{N}
\newcommand{\eps}{\varepsilon}
\PaperTitle{Equality and symmetry breaking in a planar octagon family}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{2 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
For the origin-symmetric octagons
\[
 L_{\eps,t}=\conv\{\pm(1,0),\pm(0,1),
 \pm(1-t\eps,1-\eps),\pm(-1+\eps,2\eps)\},
\]
we compare the vertex index $V$, which permits arbitrary finite enclosing
polygons, with its origin-centered quadrilateral restriction $W$.
For each fixed real $t$ and sufficiently small positive $\eps$, exact equality
holds when $t<\sqrt2-1$ or $t\ge\sqrt2/3$. In the intervening open interval,
\[
 W(L_{\eps,t})-V(L_{\eps,t})
 =\frac{(1-t)(t-\sqrt2+1)}{4\sqrt2}\eps^2+O(\eps^3)>0.
\]
At $t=\sqrt2-1$, the first nonzero term is instead
$(23\sqrt2-32)\eps^3/16$. A moving-facet gauge plateau controls arbitrary
nearby enclosures; exact product monotonicity centers the competing
orientation. Matching feasible polygons yield scalar envelopes of the actual
indices. The result is conditional on the previously obtained hexagon minimum,
pentagon bound and complete equality classification. No effective parameter
cutoff or uniform classification across the transitions is obtained.
\end{abstract}
\PaperAssuranceStatus{The results are provisional candidate theorems,
conditional on earlier candidate results about the limiting hexagon.
The research proof and preceding manuscript received adversarial AI
correctness review, and exact finite checks support the algebra and
enclosure inequalities. The continuous
arguments and imported premises have not received the human or mechanical
verification needed to treat the conclusions as established. No qualified
human mathematical examination or formal proof verification is documented.}

\section{Introduction}
\label{sec:introduction}

For an origin-symmetric convex body \(K\subset\mathbb R^2\) with interior,
write \(N_K(x)=\inf\{\lambda>0:x\in\lambda K\}\) for its gauge. Its vertex
index is
\[
 V(K)=\inf\left\{\sum_{x\in\operatorname{vert}P}N_K(x):
                    K\subset P,\ P\text{ a polygon}\right\}.
\]
The sum is over distinct actual extreme vertices, so redundant points are
not counted as vertices. We compare this with
\[
 W(K)=\inf\left\{\sum_{x\in\operatorname{vert}P}N_K(x):
          K\subset P,\ P\text{ an origin-centered quadrilateral}\right\}.
\]
Thus \(V(K)\leq W(K)\). The symmetry of \(K\) makes centered enclosures
natural candidates, but does not imply equality of these two values.
The vertex-index problem is studied in \cite{BezdekLitvak}; the present
question concerns the cost of imposing symmetry on a minimizing enclosure.
A rational octagon with \(V(K)<W(K)\) was given in
\cite{BarritzSymmetryBreaking}.

We consider the family
\begin{equation}\label{eq:family}
 L_{\eps,t}=\conv\{\pm e_1,\pm e_2,
              \pm(1-t\eps,1-\eps),\pm(-1+\eps,2\eps)\},
 \qquad \eps>0,\quad t\in\mathbb R.
\end{equation}
It tends to the affine-regular hexagon
\(H=\conv\{\pm e_1,\pm e_2,\pm(1,1)\}\).
Throughout, set
\begin{equation}\label{eq:constants}
 \begin{gathered}
 \rho=\sqrt2,\quad T=1+\rho,\quad B=T/2,\quad \Cstar=3+2\rho,\\
 \tau=\rho-1,\qquad t_c=\rho/3.
 \end{gathered}
\end{equation}
At \(t=9/20\), setting \(\eps=20\sigma\), where \(\sigma\) denotes the
earlier paper's parameter,
\eqref{eq:family} is the octagon family of \cite{BarritzQuadraticGap},
where a positive quadratic gap was obtained. The result below determines
the complete fixed-direction selection rule, including exact equality
regions and the exceptional cubic boundary.

\begin{theorem}\label{thm:classification}
Assume the two imported hexagon premises stated in
Section~\ref{sec:imports}. For every fixed real \(t\), there is
\(\eps_0(t)>0\) such that \(L_{\eps,t}\) is a genuine octagon for
\(0<\eps<\eps_0(t)\), and
\begin{equation}\label{eq:gap-classification}
 W(L_{\eps,t})-V(L_{\eps,t})=
 \begin{cases}
  0,&t<\tau\ \text{or}\ t\geq t_c,\\[2mm]
  \displaystyle\frac{23\rho-32}{16}\eps^3+O(\eps^4),&t=\tau,\\[2mm]
  \displaystyle\frac{(1-t)(t-\tau)}{4\rho}\eps^2+O(\eps^3),
      &\tau<t<t_c.
 \end{cases}
\end{equation}
In particular, eventually \(V<W\) exactly for
\(\tau\leq t<t_c\); equality is exact in the other two parameter regions.
\end{theorem}

The order of quantifiers is essential: \(t\) is fixed before
\(\eps\to0^+\). The theorem gives neither an effective cutoff nor a
uniform branch-selection statement through the transitions. It classifies
values, not all minimizing polygons.

The proof first localizes every actual minimizer near one of three
hexagon equality families. Four necessary containment inequalities then
eliminate two polygon corners and give lower bounds, without asserting
that the resulting relaxed polygon is feasible. In two orientations an
ordinary transverse cusp reduces the problem to two radial parameters.
The remaining orientation has a new flat interval of width \(O(\eps)\)
in its gauge. We clip to this interval, minimize over the resulting cap,
and use exact product derivatives to force its relaxed minimum to be
centered. Feasible matching polygons turn these lower bounds into
envelopes of the actual indices. Comparing optimized scalar branches
then gives the two transitions. At the lower transition, a common
first minimizing drift is needed before the cubic gap can be extracted.
The crux is the moving-facet plateau reduction and exact centering in
Sections~\ref{sec:plateau}--\ref{sec:centering}.

\section{Hexagon premises and localization}
\label{sec:imports}

We use the following previously stated candidate results conditionally,
without re-proving their complete contact classifications.
\begin{enumerate}
\item[(H1)] The hexagon satisfies \(V(H)=W(H)=\Cstar\), and every genuine
five-vertex enclosure of \(H\) has cost at least \(6\)
\cite[Theorem~1.1 and Section~5]{BarritzHexagon}.
\item[(H2)] Every minimum quadrilateral enclosure of \(H\), after cyclic
labelling, belongs to one of the three families \(R^j\bar P(Q,S)\),
\(j=0,1,2\), where
\begin{equation}\label{eq:rotation-family}
 R=\begin{pmatrix}1&-1\\1&0\end{pmatrix},\qquad
 \bar P=(\bar p,\bar q,\bar r,\bar s),
\end{equation}
\begin{equation}\label{eq:equality-family}
 \begin{gathered}
 \bar p=\left(\frac z{z-1},\frac S{z-1}\right),\
 \bar q=(0,Q),\\
 \bar r=\left(-\frac z{z-1},-\frac Q{z-1}\right),\
 \bar s=(0,-S),\\
 Q,S\geq1,\qquad z=Q+S=T.
 \end{gathered}
\end{equation}
This is the complete equality-set lemma in
\cite[Lemma~3.1]{BarritzFirstOrder}, not merely a construction of some minimizers.
\end{enumerate}
The value \(\Cstar<6\) in (H1) differs from the hexagon value \(6\)
asserted in the abstract and Remark~2 after Theorem~4.1(ii) of
\cite{BezdekLitvak}. The explicit rational enclosure in
\cite[Section~1]{BarritzHexagon} already gives \(V(H)\leq204/35<6\).
The reflection exchanging \(Q,S\) is already covered by this description,
and \(R^3=-I\) is absorbed by cyclic labelling. Write
\[
 E=\{(Q,S):Q,S\geq1,\ Q+S=T\}.
\]
This compact set includes its two endpoints. Allowing \(z\) near \(T\)
in \eqref{eq:equality-family} gives the radial cost
\begin{equation}\label{eq:G}
 G(z)=z+\frac{2z}{z-1}=\frac{z(z+1)}{z-1},\qquad
 G(z)-\Cstar=\frac{(z-T)^2}{z-1}.
\end{equation}

Write
\[
 a=1-t\eps,\quad b=1-\eps,\quad
 v_\eps=(a,b),\quad w_\eps=(-b,2\eps),\quad
 h=\frac{1-2\eps}{b},\quad k=1+(2t-1)\eps.
\]
All intermediate uniform statements below concern a prescribed compact
interval of \(t\)'s. Constants and sufficiently small \(\eps\) ranges may
depend on that interval and on the fixed compact neighborhoods used.

\begin{lemma}\label{lem:geometry}
For every fixed real \(t\), the generators in \eqref{eq:family} are the
eight actual vertices, in the order
\[
 e_1,v_\eps,e_2,w_\eps,-e_1,-v_\eps,-e_2,-w_\eps,
\]
for sufficiently small \(\eps>0\). Its gauge is
\begin{equation}\label{eq:gauge}
 \begin{gathered}
 N(x)=N_{L_{\eps,t}}(x)=\max_{0\leq i\leq3}|\nu_i\cdot x|,
 \\ \nu_0=(1,t\eps/b),\qquad \nu_1=(\eps/a,1),\\
 \nu_2=(-h,1),\qquad \nu_3=(-1,1/2).
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
The four distinct consecutive-edge turn determinants are
\[
 1-(1+t)\eps,\quad
 1-(1+t)\eps+(2t-1)\eps^2,\quad
 \eps,\quad \eps+(2t-1)\eps^2.
\]
They are positive for sufficiently small \(\eps>0\). Coordinate signs
give the displayed angular order, and the axis diamond supplies interior.
Each \(\nu_i\) has value \(1\) on its corresponding adjacent pair
\((e_1,v_\eps),(v_\eps,e_2),(e_2,w_\eps),(w_\eps,-e_1)\).
These are precisely the supporting sides, proving \eqref{eq:gauge}.
At zero, \(\nu_3\) subdivides an edge of \(H^\circ\); at positive \(\eps\)
its side is genuine and its contribution to the gauge cannot be omitted.
\end{proof}

\begin{lemma}\label{lem:localization}
Under (H1)--(H2), both indices are attained for small \(\eps\).
Every unrestricted minimizer is then a genuine quadrilateral. As
\(\eps\to0^+\), its cyclic vertex list lies arbitrarily close to the union
of the three compact equality families \eqref{eq:equality-family}.
A centered minimizer limits to a member with \(Q=S=B\).
These localization conclusions are uniform on compact \(t\) intervals.
\end{lemma}
\begin{proof}
The bodies converge multiplicatively to \(H\), uniformly on such intervals.
Fixed inner and outer Euclidean balls therefore bound the bodies, their
gauges are uniformly equivalent to the Euclidean norm, and their gauges
converge uniformly on bounded sets. Scaling an \(H\) enclosure gives
\(V,W\leq\Cstar+O(\eps)<6\).

Every actual extreme enclosure vertex has gauge at least \(1\): a point
in the interior of the enclosed body is interior to the enclosing polygon. Thus a
cost below \(6\) allows at most five actual vertices. Bounded cost bounds
each vertex. For fixed \(\eps\), pass in a minimizing sequence to one
cardinality and then to a convergent cyclic list. Convex-hull containment
passes to the limit. Discarding redundant slots can only decrease the
cost, so the limiting actual hull attains the infimum.

For reference, every triangle enclosure of a symmetric body costs at
least \(6\). If \(0=\sum_{i=1}^3\alpha_i p_i\), where \(\alpha_i>0\)
and \(\sum\alpha_i=1\), its triangular gauge at \(-p_i\) is
\((1-\alpha_i)/\alpha_i\). Symmetry and containment imply
\(\sum N(p_i)\geq\sum\alpha_i^{-1}-3\geq6\).

Now let \(\eps\to0\), with \(t\) in a fixed compact interval. The limiting
slot sum is at most \(\Cstar\) by the scaling upper bound, and at least
\(\Cstar\) because its hull encloses \(H\); hence it equals \(\Cstar\).
A limiting
genuine triangle or pentagon contradicts its cost bound \(6\), using
(H1) for the pentagon. If a vertex slot merges, becomes nonextreme, or
becomes an unnecessary collinear slot, its limiting gauge is still at
least \(1\). Discarding it gives an \(H\) enclosure of cost at most
\(\Cstar-1\), contradicting \(V(H)=\Cstar\). A lower-dimensional hull
cannot contain \(H\). Every limiting list is therefore a genuine
cost-\(\Cstar\) quadrilateral, and (H2) applies.

For \(W\), compactness of the two diagonal vectors gives attainment;
a dependent limit cannot enclose a two-dimensional body. Centeredness
in the equality families gives \(Q=S=B\). A sequence violating uniform
localization would, by compactness of the \(t\) interval, have a
subsequence with one of these limits, a contradiction.
\end{proof}

\section{Containment wedges and the two point cusps}
\label{sec:wedge}

The following lower reduction uses the wedge mechanism of
\cite[Sections~4--5]{BarritzQuadraticGap}.
We give its hypotheses and estimates for the present parameters; the older
single-direction statement is not treated as an all-\(t\) theorem.

Let \(p,q,r,s\) be counterclockwise corners near an equality member of
orientation \(j\). Associate actual body points with the four sides
as follows:
\begin{center}
\begin{tabular}{c|cccc|c}
\(j\)&\(h_A\)&\(h_B\)&\(h_C\)&\(h_D\)&selected \(p,r\) forms\\ \hline
0&\(v_\eps\)&\(w_\eps\)&\(-v_\eps\)&\(-w_\eps\)&\(\nu_0,-\nu_0\)\\
1&\(e_2\)&\(-v_\eps\)&\(-e_2\)&\(v_\eps\)&\(\nu_1,-\nu_1\)\\
2&\(-e_1\)&\(-e_2\)&\(e_1\)&\(e_2\)&\(\nu_2,-\nu_2\)
\end{tabular}
\end{center}
Define
\begin{equation}\label{eq:starred}
 p^*=\operatorname{line}(q,h_A)\cap\operatorname{line}(s,h_D),
 \qquad
 r^*=\operatorname{line}(q,h_B)\cap\operatorname{line}(s,h_C).
\end{equation}
Their denominators are nonzero near the compact limiting families.
The starred polygon need not enclose the body.

Put \(J(x,y)=(y,-x)\). Side containment gives the four necessary inequalities
\begin{align}
 J(q-h_A)\cdot(p-p^*)&\geq0,&
 J(h_D-s)\cdot(p-p^*)&\geq0,\nonumber\\
 J(h_B-q)\cdot(r-r^*)&\geq0,&
 J(s-h_C)\cdot(r-r^*)&\geq0. \label{eq:wedge-inequalities}
\end{align}
For example, the first is obtained by expanding
\(\det(q-p,h_A-p)\geq0\) around \(p^*\).
At \(\eps=0\), pull back by \(R^j\). The two covector pairs are
\[
 (Q-1,1),(S,-1),\qquad (-Q,1),(1-S,-1).
\]
Their sums, divided by \(z-1\), are the selected positive and negative
corner forms. Thus both dual multipliers are \(1/(z-1)>0\), including
at \(Q=1\) or \(S=1\). Positivity persists in fixed compact neighborhoods.
Since \(N(p)\geq\nu_j\cdot p\) and \(N(r)\geq-\nu_j\cdot r\),
these positive multipliers give
\begin{equation}\label{eq:wedge-bound}
 N(p)+N(r)\ \geq\ \nu_j\cdot(p^*-r^*).
\end{equation}
This is a lower bound from necessary containment inequalities, not a
feasible replacement of the original polygon. It uses only valid gauge
forms and the positive multipliers. Separately, evaluating the signed
polar forms at the two limiting starred corners gives strict gaps between
each selected form and its competitors, uniformly on \(E\). These gaps
persist nearby and will justify the actual-gauge equalities at the matching
corners in Section~\ref{sec:feasibility} and
Proposition~\ref{prop:j1-centering}.

For \(j=0,2\), let \((f,g)\) be respectively
\((\nu_1,\nu_2)\) and \((-\nu_0,-\nu_1)\). Define coordinates by
\[
 f(q)=Q+\xi/2,\quad g(q)=Q-\xi/2,\qquad
 f(s)=-S+\eta/2,\quad g(s)=-S-\eta/2.
\]
The coordinate matrices remain invertible. The only locally active
forms at \(q,s\) are the indicated pair and its negatives, so
\begin{equation}\label{eq:point-cusp}
 N(q)=Q+|\xi|/2,\qquad N(s)=S+|\eta|/2.
\end{equation}
Set \(\Gamma_j=Q+S+\nu_j\cdot(p^*-r^*)\). At zero, in the pulled-back
coordinates,
\[
 q=(\xi,Q+\xi/2),\qquad s=(\eta,-S+\eta/2).
\]
Differentiating the contact-line systems at \(\xi=\eta=0\) gives
\[
 dp_x^*=dr_x^*
 =-\frac{(Q-\tfrac12)d\xi+(S-\tfrac12)d\eta}{(z-1)^2}.
\]
The transverse derivatives of the smooth corner sum therefore cancel.
The reset cost is \(G(Q+S)\), whose radial derivatives vanish on \(E\).

Here and in the next section the order of neighborhood choices matters.
First choose a fixed outer compact neighborhood of \(E\), with all
denominators, dual multipliers and gauge gaps controlled. Make its
transverse derivative bounds at most \(1/8\), and its reset radial
derivative bounds at most \(1/4\); then choose a smaller inner neighborhood
whose reset and clamp paths stay in the outer one. This is possible by
the cancellation and \(G'(T)=0\). If
\(P_0=(|\xi|+|\eta|)/2\), resetting \(\xi,\eta\) costs at most \(P_0/4\).
Actual extreme vertices satisfy \(N(q),N(s)\geq1\), hence
\[
 (1-Q)_+\leq|\xi|/2,\qquad (1-S)_+\leq|\eta|/2.
\]
Raising \(Q,S\) to \(Q^+=\max(Q,1),S^+=\max(S,1)\) costs at most another
\(P_0/4\). This is the reset-and-clamp mechanism of
\cite[Section~5]{BarritzQuadraticGap}, with the present parameter-dependent
bounds just verified. We have proved
\begin{equation}\label{eq:point-clamp}
 \operatorname{cost}(P)\geq F_j(\eps,t,Q^+,S^+)
                              +\frac{|\xi|+|\eta|}{4},
\end{equation}
where \(F_j\) is the zero-transverse selected cost. The reset rays are
\(q=Qe_2,s=-Se_2\) for \(j=0\), and
\(q=-Qv_\eps,s=Sv_\eps\) for \(j=2\). For centered configurations,
\(Q=S,\eta=-\xi\), and the operations preserve the centered radial relation.
All choices are uniform on a prescribed compact \(t\) interval.

\section{The radial product problem}
\label{sec:radial}

Fix a sufficiently small closed interval
\[
 I=[T-\zeta,T+\zeta]\subset(2,\infty).
\]
The inner neighborhoods in the preceding reduction are chosen small
enough that the clamped sums lie in \(I\).
We may shrink \(I\) and these neighborhoods for a fixed \(t\) or a
prescribed compact \(t\) interval. This leaves the scalar costs
\(E_2,C_2,A_1,R_1\) defined below unchanged for sufficiently small
\(\eps\): their critical branches converge to \(T\) and remain interior,
as established in Section~\ref{sec:selection}.
For orientation 2, put \(z=Q+S,\ \pi=QS\). Direct intersection gives
\begin{align}
 p^*&=\frac{(\pi a(a-b)-Sa,\ \pi b(a-b)+Qb)}{Qa+Sb-1},\nonumber\\
 r^*&=\frac{(-\pi a(a-b)+Qa,\ -\pi b(a-b)-Sb)}{Qb+Sa-1}.
 \label{eq:j2-corners}
\end{align}
The reduced cost \(F_2=Q+S+\nu_2\cdot(p^*-r^*)\) is \(zN_2/D_2\), where
\begin{align}
 D_2&=abz^2+(a-b)^2\pi-(a+b)z+1,\label{eq:j2-denominator}\\
 N_2&=abz^2+\pi(a-b)[(a+b)(b-ah)+(a-b)]\nonumber\\
    &\hspace{14mm}+z(a^2h-a+b^2-b)+1-ah-b.\label{eq:j2-numerator}
\end{align}
Here \(D_2=(Qa+Sb-1)(Qb+Sa-1)>0\) on the fixed neighborhood.
For fixed \(z\), the allowed product interval is
\begin{equation}\label{eq:product-range}
 z-1\leq\pi\leq z^2/4.
\end{equation}
Both numerator and denominator are affine in \(\pi\). Thus \(F_2\) is
monotone or constant on this interval for each \(z\), regardless of how
the monotonicity direction changes with \(z\). Define scalar costs
\begin{equation}\label{eq:E2-C2}
 E_2(\eps,t)=\min_{z\in I}F_2(z,z-1),\qquad
 C_2(\eps,t)=\min_{z\in I}F_2(z,z^2/4).
\end{equation}
The unrestricted radial minimum is exactly \(\min(E_2,C_2)\); the
centered radial minimum is \(C_2\).

\subsection{Matching polygons and feasibility}
\label{sec:feasibility}

Both scalar endpoints have actual matching enclosures. At \(Q=1\),
\(q=-v_\eps\), so its two incident contact lines are adjacent body-edge
lines. At \(Q=S\), put \(X=Qa,Y=Qb\). The two strip normals are
\[
 \alpha=((1-Y)/X,1),\qquad \beta=(-1,(X-1)/Y).
\]
The delicate slack is
\begin{equation}\label{eq:centered-slack}
 1-\beta\cdot w_\eps
   =\eps\left[1-\frac{2(X-1)}Y\right],
\end{equation}
whose divided limit is positive near \(Q=B\).

For completeness, Table~\ref{tab:feasibility} records all directed
side/generator sign types used here and in the centered cap construction
below. For a directed side \(A\to B\) and body generator \(g\), use the
containment determinant \(\det(B-A,g-A)\). Each row refers to the
\(32\) determinants from four directed sides and eight generators. The
entries follow by substituting the displayed line intersections; a positive
limiting entry stays positive uniformly on the relevant compact scalar
neighborhood.

In both orientation-2 rows the four exact contacts are \(-e_1,-e_2,e_1,e_2\)
on the sides \(p^*\to q,q\to r^*,r^*\to s,s\to p^*\), respectively.
At \(Q=1\), the generator \(-v_\eps=q\) is an additional contact on each
of its two incident sides. In the orientation-1 row the four exact contacts
on those sides are \(e_2,-v_\eps,-e_2,v_\eps\), respectively.

The two remaining zero-limit determinants in the orientation-2 rows are
\[
 Z_p(\eps)=\det(q-p^*,w_\eps-p^*),\qquad
 Z_r(\eps)=\det(s-r^*,-w_\eps-r^*).
\]
Their derivatives below mean \(d/d\eps\) at \(\eps=0\), with the radial
coordinates and \(t\) held fixed. In the first row, with \(Q=1\),
\(Z_p'(0)\) and \(Z_r'(0)\), in that order, are
\[
 \frac{S+1}{S},\qquad \frac{(S+1)(2-S)}S,
\]
both positive near \(S=\rho\) and independent of \(t\). Its four limiting
corner turns are
\[
 \frac{(S+1)^2}{S^2},\quad \frac{(S+1)^2}{S},\quad
 \frac{(S+1)^2(2S-1)}{S^2},\quad \frac{(S+1)^2}{S}.
\]
In the second row, with \(Q=S\), both \(Z_p'(0)\) and \(Z_r'(0)\) equal
\(2Q(2-Q)/(2Q-1)>0\), and all four limiting turns equal
\(4Q^2/(2Q-1)>0\). These turn inequalities make the matching polygons
genuine quadrilaterals. The selected starred-corner gauges have the strict
margins established in Section~\ref{sec:wedge}; the other two gauges
are exactly \(Q,S\), since their vertices are multiples of actual body
vertices. Exact contacts remain zero, while each other zero-limit
determinant is \(\eps\) times an analytic function with positive limit.
Finitely many such functions and compactness give one common small-\(\eps\)
range. This is the uniform argument behind the table, rather than an
inference from finitely many numerical samples.

\begin{center}
\begin{minipage}{\textwidth}
\centering
\refstepcounter{table}\label{tab:feasibility}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrr}
Matching configuration&Exact contacts&Positive limits&Other zero limits\\ \hline
Orientation 2, \(Q=1,\ S\) near \(\rho\)&6&24&2\\
Orientation 2, \(Q=S\) near \(B\)&4&26&2\\
Orientation 1, \(Q=S\) near \(B\), all caps&4&28&0
\end{tabular}
\par\medskip
{\small Table~\thetable: Complete side/generator sign bookkeeping
for the matching families.\par}
\end{minipage}
\end{center}

\subsection{Derivative and the discarded orientation}
\label{sec:radial-expansions}

Direct Taylor expansion of the rational cost in
\eqref{eq:j2-denominator}--\eqref{eq:j2-numerator}, with \(z,\pi\) fixed, gives
\begin{align}
 F_2&=G(z)+\eps f_{21}(z)+\eps^2f_{22}(z,\pi)+O(\eps^3),\nonumber\\
 f_{21}(z)&=\frac{z(t+2-z)}{(z-1)^2},\label{eq:j2-first}\\
 f_{22}(z,\pi)&=\frac{z}{(z-1)^3}
 \bigl[-2\pi t^2z+2\pi tz+2\pi t-2\pi
       +t^2z^2-tz^2+t-z^2+3z-1\bigr].\label{eq:j2-second}
\end{align}
The support reproduces these coefficient identities by exact finite checks.
The exact product derivative is
\begin{equation}\label{eq:j2-product-derivative}
 \partial_\pi F_2=
 \frac{z(1-t)\eps^2a[(a+b)z-2]
            [(t+(1-2t)\eps)z-1]}{D_2^2}.
\end{equation}

For orientation 0, let \(\kappa=2a\eps+b^2\), which is distinct from
the gauge coefficient \(k\). Its reset cost is
\begin{align*}
 D_0&=abz^2+(a-b)^2\pi-\kappa(a+b)z+\kappa^2,\\
 E_0&=b(a+b)z-2b\kappa-az^2+2(a-b)\pi+\kappa z,\\
 F_0&=z+\frac{t\eps z}{b}
       +\frac{z\{ab[(a+b)z-2\kappa]+t\eps E_0\}}{D_0}.
\end{align*}
Its first coefficient is also \(f_{21}\), and
\begin{equation}\label{eq:j0-j2-comparison}
 F_0-F_2=(1-2t)\frac{z(z+1)}{(z-1)^2}\eps^2+O(\eps^3).
\end{equation}
Thus \(F_0>F_2\) uniformly on compact \(t\) intervals below \(1/2\),
for sufficiently small \(\eps\). We need no matching orientation-0
enclosure: \(F_0\) is used only as a lower relaxation.

\section{The moving-facet plateau}
\label{sec:plateau}

Orientation 1 has a different local gauge geometry. Near its negative-axis
corner, set \(Q=\nu_3\cdot q\), \(y=q_y\), so \(q=(-Q+y/2,y)\).
Direct evaluation in \eqref{eq:gauge} gives the exact local formula
\begin{equation}\label{eq:plateau-gauge}
 N(q)=Q+\max\left\{0,-\frac{ky}{2b},
                            \frac{y-2Q\eps}{2b}\right\}.
\end{equation}
The other signed forms have strict limiting gaps. Its flat interval is
\(0\leq y\leq2Q\eps\). The same formula applies to \(-s\), with
\(S=-\nu_3\cdot s\) and \(Y=-s_y\).
\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1.05cm,y=1.05cm,>=stealth]
 \draw[->,gray] (-2.5,0)--(4.6,0) node[right] {$y$};
 \draw[->,gray] (0,-.35)--(0,2.25) node[above] {$\Nrm(q)-Q$};
 \draw[very thick] (-2.05,1.65)--(0,0)--(2.1,0)--(4.05,1.65);
 \fill (0,0) circle (1.5pt);
 \fill (2.1,0) circle (1.5pt);
 \node[below left] at (0,0) {$0$};
 \node[below] at (2.1,0) {$2\eps Q$};
 \node[above,rotate=-39] at (-1.28,1.16) {$-ky/(2b)$};
 \node[above,rotate=40] at (3.25,1.14) {$(y-2\eps Q)/(2b)$};
 \node[below] at (1.05,-.62) {active short-facet plateau};
\end{tikzpicture}
\caption{The transverse gauge excess at
$q=(-Q+y/2,y)$, with $Q>0$ fixed. The schematic shows the two positive
slopes in magnitude and the exact zero interval. Clipping $y$ into
$[0,2\eps Q]$ is controlled by this gauge excess; it is a lower-bound
operation and does not assert feasibility of a clipped polygon.}
\label{fig:plateau}
\end{figure}

The difficulty is that this interval shrinks with \(\eps\), while
compact localization alone gives no \(O(\eps)\) displacement estimate
for an arbitrary minimizer. The following clipping argument avoids
requiring one.

Set \(P_q=N(q)-Q\), \(P_s=N(s)-S\). For a common \(c>0\),
\begin{equation}\label{eq:plateau-penalties}
 P_q\geq c\,\operatorname{dist}(y,[0,2Q\eps]),\qquad
 P_s\geq c\,\operatorname{dist}(Y,[0,2S\eps]).
\end{equation}
Let
\[
 \Gamma(\eps,t,Q,S,y,Y)=Q+S+\nu_1\cdot(p^*-r^*),
\]
using the orientation-1 contacts in \eqref{eq:starred}. At zero,
\(R^{-1}q=(y,Q+y/2)\) and
\(R^{-1}s=(-Y,-S-Y/2)\), so the cancellation in
Section~\ref{sec:wedge} applies with \(\xi=y,\eta=-Y\).
Both transverse derivatives vanish on \(E\), and
\(\Gamma(0,t,Q,S,0,0)=G(Q+S)\).

\begin{lemma}[Clipping to the plateau]\label{lem:plateau-clamp}
Every actual orientation-1 quadrilateral in a sufficiently small fixed
inner neighborhood satisfies
\begin{equation}\label{eq:plateau-clamp}
 \operatorname{cost}(P)\geq
 \widehat{\mathcal H}(\eps,t,Q^+,S^+,\lambda,\mu)
                         +(P_q+P_s)/2,
\end{equation}
for some \(\lambda,\mu\in[0,1]\), where
\[
 \widehat{\mathcal H}(\eps,t,Q,S,\lambda,\mu)
       =\Gamma(\eps,t,Q,S,2\eps Q\lambda,2\eps S\mu).
\]
Centeredness is preserved: a centered original configuration has
\(Q^+=S^+\) and \(\lambda=\mu\).
\end{lemma}
\begin{proof}
Choose an outer compact neighborhood
\(\operatorname{dist}_1((Q,S),E)\leq d\), \(|y|,|Y|\leq d\), with
\(Q,S>1/2\), nonzero intersection denominators, positive dual multipliers
and strict selected starred-corner gauge gaps. Choose \(d\) and then
\(\eps_0\) so that
\[
 \frac{k}{2b},\frac1{2b}\geq c,\quad
 |\Gamma_y|,|\Gamma_Y|\leq c/4,\qquad
 |\widehat{\mathcal H}_Q|,|\widehat{\mathcal H}_S|\leq1/4
\]
on the corresponding compact domains, with \(\lambda,\mu\in[0,1]\).
The radial derivative bounds follow from \(G'(T)=0\); all functions are
analytic with nonzero denominators there. Shrink \(\eps_0\) now so that
\(2M\eps_0\leq d/8\), where \(M\) bounds the radial coordinates.
Only after these outer estimates are fixed choose an inner neighborhood
of radius at most \(d/8\), small enough to keep the clamped sums in \(I\).

Clip \(y,Y\) to their two flat intervals. By
\eqref{eq:plateau-penalties}, this changes \(\Gamma\) by at most
\((P_q+P_s)/4\). Since the original vertices are actual extremes,
\[
 (1-Q)_+\leq P_q,\qquad (1-S)_+\leq P_s.
\]
Keep the clipped fractions
\(\lambda=y/(2\eps Q)\), \(\mu=Y/(2\eps S)\) fixed and raise \(Q,S\)
to \(Q^+,S^+\). The derivative bounds for
\(\widehat{\mathcal H}\) make this second loss at most
\((P_q+P_s)/4\). The radial path remains within distance \(d/4\)
of \(E\), and the physical cap heights stay at most \(2M\eps_0\).
Thus every path remains in the already chosen outer neighborhood.
Adding the original gauge penalties to \eqref{eq:wedge-bound} proves
\eqref{eq:plateau-clamp}. If the polygon is centered, \(Q=S,y=Y\);
both operations preserve equality of the radial coordinates and fractions.
Neither operation asserts feasibility of the relaxed polygon.
\end{proof}

\section{Exact centering of the competing orientation}
\label{sec:centering}

After Lemma~\ref{lem:plateau-clamp}, rename the clamped radial coordinates
\(Q,S\). With \(u=Q\lambda,\ v=S\mu\), the two corners are
\begin{equation}\label{eq:cap-coordinates}
 q=(-Q+u\eps,2u\eps),\qquad
 s=(S-v\eps,-2v\eps),\qquad
 0\leq u\leq Q,\quad0\leq v\leq S.
\end{equation}
Here \(v\) is a scalar cap coordinate, distinct from the body point
\(v_\eps\). Define \(\mathcal H=Q+S+\nu_1\cdot(p^*-r^*)\),
where \(p^*=\operatorname{line}(q,e_2)\cap\operatorname{line}(s,v_\eps)\)
and \(r^*=\operatorname{line}(q,-v_\eps)\cap\operatorname{line}(s,-e_2)\).
Put \(U=u+v\). Direct Taylor expansion of this rational line-intersection
cost, with \(Q,S,u,v\) fixed, gives
\begin{align}
 \mathcal H&=G(z)+\eps f_{11}(z)
                      +\eps^2 f_{12}(z,\pi,U)+O(\eps^3),\nonumber\\
 f_{11}(z)&=\frac{z(1-2t)}{(z-1)^2},\label{eq:j1-first}\\
 f_{12}&=-\frac{1}{(z-1)^3}
 \bigl\{2\pi(z-2U)^2+(2-4z)U^2\nonumber\\
 &\hspace{11mm}+[4z^2-z-1-2t(z-1)]U
                  +tz^2+tz-2t^2z-z^3\bigr\}.\label{eq:j1-second}
\end{align}
The coefficient identities are reproduced in the support.
The remainder is uniform together with its first two cap derivatives:
the exact functions are rational and their denominators stay uniformly
away from zero on a slightly enlarged compact domain.

\begin{lemma}\label{lem:cap-corners}
For sufficiently small positive \(\eps\), the minimum of
\(\mathcal H\) over the cap rectangle in \eqref{eq:cap-coordinates}
occurs at one of the two same-ray corners
\((u,v)=(0,0)\) or \((Q,S)\).
\end{lemma}
\begin{proof}
The curvature and chord excess of the second coefficient are
\begin{align}
 \partial_U^2f_{12}
   &=-\frac{2(8\pi-4z+2)}{(z-1)^3}<0,\label{eq:cap-curvature}\\
 f_{12}(U)-\left(1-\frac Uz\right)f_{12}(0)-\frac Uz f_{12}(z)
   &=\frac{(8\pi-4z+2)U(z-U)}{(z-1)^3}.\label{eq:cap-chord}
\end{align}
Indeed \(\pi\geq z-1\) implies \(8\pi-4z+2\geq4z-6>0\).
The uniform twice-differentiated remainder therefore makes the exact
\(\mathcal H\) separately strictly concave in \(u,v\).
Taking endpoints in one coordinate and then the other reduces its
minimum to four corners. At either mixed corner \(U=Q\) or \(S\),
\(U(z-U)=\pi\) is bounded away from zero. The positive chord excess
of order \(\eps^2\) dominates the \(O(\eps^3)\) remainder, so a mixed
corner is strictly more expensive than the cheaper same-ray corner.
This compares relaxed costs; feasibility of the mixed corners is not needed.
\end{proof}

The surviving rays are
\[
 q=-Qe_1,\ s=Se_1,\qquad\text{or}\qquad
 q=Qw_\eps,\ s=-Sw_\eps.
\]
Their exact product derivatives, rather than just their Taylor
coefficients, force centering. In axis coordinates take contacts
\((0,1)\), \((\alpha,\beta)\), and selected form \(\gamma x+y\).
Writing \(d_1=\beta-1,\ \ell=z-\alpha\), direct intersection yields
\begin{equation}\label{eq:same-ray-kernel}
 \begin{aligned}
 \mathcal R&=z+
 \frac{z\{\ell(2\beta+\gamma\alpha)+\beta d_1z
                  +\gamma d_1(\beta+1)\pi\}}{D_1},
 \\D_1&=\ell^2+d_1z\ell+d_1^2\pi.
 \end{aligned}
\end{equation}
For example its corners are
\[
 \begin{aligned}
 p^*&=\left(\frac{Q(\alpha+Sd_1)}{Q\beta+S-\alpha},
                 \frac{\beta z}{Q\beta+S-\alpha}\right),\\
 r^*&=\left(-\frac{S(\alpha+Qd_1)}{Q+S\beta-\alpha},
                 -\frac{\beta z}{Q+S\beta-\alpha}\right).
 \end{aligned}
\]
Differentiating \eqref{eq:same-ray-kernel} gives
\begin{equation}\label{eq:same-ray-product}
 \partial_\pi\mathcal R=
 \frac{z\beta d_1[(\beta+1)z-2\alpha]
                    [\gamma(z-\alpha)-d_1]}{D_1^2}.
\end{equation}
For the axis ray, \(\alpha=a,\beta=b,\gamma=\eps/a\), so
\begin{equation}\label{eq:axis-negative}
 \partial_\pi\mathcal R
  =-\frac{bz^2\eps^2[(b+1)z-2a]}{aD_1^2}<0.
\end{equation}
For the \(w_\eps\) ray, the change
\((x',y')=(x/b,y+2\eps x/b)\) gives
\[
 \alpha=a/b,\qquad
 \beta=(b^2+2a\eps)/b,\qquad
 \gamma=\eps(b-2a)/a.
\]
In this case
\begin{equation}\label{eq:w-negative}
 \partial_\pi\mathcal R
  =-\frac{(b/a)\beta z^2(\beta-1)^2[(\beta+1)z-2\alpha]}{D_1^2}<0.
\end{equation}
The signs hold for every fixed real \(t\) and small positive \(\eps\).
In particular
\[
 \beta-1=\frac{\eps[1+(1-2t)\eps]}b>0;
\]
it does not vanish at \(t=1/2\).
Both costs are minimized at the maximum product \(z^2/4\), hence at
\(Q=S\), exactly.

These centered matching polygons are feasible. At \(Q=S\) near \(B\),
substitution in the four contact-line intersections gives the third row
of Table~\ref{tab:feasibility}, uniformly for
\((\lambda,\mu)\in[0,1]^2\); the limiting turns are again
\(4Q^2/(2Q-1)>0\). Compactness of the cap rectangle, together with
the strict limiting predicates, gives uniform containment. At
\(\lambda=\mu\) the configuration is centered. The \(q,s\) gauges are
exactly \(Q,S\) on the plateau, where ties are intentional. The strict
gauge margins used here concern the starred corners and irrelevant
forms, not uniqueness of the plateau gauges.

The contrast with the uncentered endpoint is useful. If \(Q=1\) on the
axis ray, \(q=-e_1\) and the side through \(q,e_2\) is \(y-x=1\), whereas
\(w_\eps\) has \(y-x=1+\eps\). On the other ray \(q=w_\eps\),
\[
 \det(-v_\eps-w_\eps,-e_1-w_\eps)=-\eps[1+(2t-1)\eps]<0.
\]
Thus neither naive \(Q=1\) same-ray endpoint is an attaining polygon.
The proof does not need either one: its relaxed minimum has already
moved to the feasible center.

Let \(A_1(\eps,t)\) and \(R_1(\eps,t)\) denote the minima over \(z\in I\)
of the centered axis and \(w_\eps\) costs. We have proved the following
exact value statement.
\begin{proposition}\label{prop:j1-centering}
Every nearby actual orientation-1 enclosure costs at least
\(\min(A_1,R_1)\), and both scalar costs have centered, feasible, genuine
matching quadrilaterals. The local unrestricted and centered minimum
values therefore agree.
\end{proposition}

\section{The actual scalar envelopes and their selection}
\label{sec:selection}

All scalar costs above equal \(G(z)\) at zero.
Since \(G'(T)=0,\ G''(T)=\rho>0\), choose \(I\) sufficiently small that
the scalar second derivatives remain positive and their endpoint
derivatives have opposite signs. Each scalar minimum then occurs at a
unique interior analytic critical branch. If its cost is
\(G+\eps f_1+\eps^2f_2+O(\eps^3)\), its first drift and optimized second
coefficient are
\begin{equation}\label{eq:scalar-optimization}
 z=T-\frac{f_1'(T)}{\rho}\eps+O(\eps^2),\qquad
 c_{\rm opt}=f_2(T)-\frac{f_1'(T)^2}{2\rho}.
\end{equation}
For the two orientation-1 rays,
\[
 c_{R1}-c_{A1}=B(2t-1).
\]
Thus \(R_1<A_1\) eventually for \(t<1/2\), and \(A_1<R_1\)
for \(t>1/2\). We retain both at \(t=1/2\); no finer tie-breaking is
needed for their common centered-attainment property.

\begin{proposition}\label{prop:envelopes}
On every compact \(t\) interval strictly below \(1/2\), there is one
small-\(\eps\) range on which
\begin{equation}\label{eq:true-envelopes}
 V(L_{\eps,t})=\min\{E_2,C_2,R_1\},\qquad
 W(L_{\eps,t})=\min\{C_2,R_1\}.
\end{equation}
For arbitrary fixed \(t\), the three local orientation slopes are
\begin{equation}\label{eq:orientation-slopes}
 k_0=k_2=Bt-\tfrac12,\qquad k_1=B(1-2t),\qquad
 k_1-k_2=B(\rho-3t).
\end{equation}
\end{proposition}
\begin{proof}
Uniform localization puts every actual minimizer into the fixed inner
neighborhoods. Orientations 0 and 2 satisfy \eqref{eq:point-clamp};
below \(1/2\), \eqref{eq:j0-j2-comparison} discards orientation 0 in
favor of the orientation-2 relaxation. The latter minimizes to
\(\min(E_2,C_2)\). Proposition~\ref{prop:j1-centering} gives \(R_1\)
as the competing lower value. Every one of these scalar costs has a
feasible matching polygon. Lower bounds and upper constructions therefore
coincide. For \(W\), the reductions preserve \(Q=S\) and the matching
polygons are centered, giving the second equality.

The slopes in \eqref{eq:orientation-slopes} are \(f_{21}(T)\) and
\(f_{11}(T)\). They remain lower slopes for relaxed infima without any
displacement estimate for actual minimizers: on the fixed radial interval,
\(G(z)\geq\Cstar+c(z-T)^2\), while
\(f_1(z)=f_1(T)+O(|z-T|)\). Completing the square gives the lower
value \(\Cstar+\eps f_1(T)-O(\eps^2)\). The analytic scalar branches
give matching first-order upper expansions where needed.
\end{proof}

For fixed \(t<t_c\), the strict first-order gap excludes orientation 1.
For fixed \(t>t_c\), it excludes orientations 0 and 2; the remaining
orientation-1 minimum has a centered matching polygon, so \(V=W\)
exactly. This argument includes \(t\geq1/2\); it does not use the
orientation-0 second-order comparison outside its proper range.

For fixed \(t<\tau\), the exact derivative
\eqref{eq:j2-product-derivative} is negative on a sufficiently small
fixed \(z\) neighborhood of \(T\): \(1-t>0\) and \(tT-1<0\).
Thus \(C_2\leq E_2\), and \eqref{eq:true-envelopes} gives \(V=W=C_2\).
For \(\tau<t<t_c\), it is positive; hence \(V=E_2,W=C_2\).

\subsection{The upper transition}
\label{sec:upper-transition}

At \(t=t_c\), first-order comparison alone does not select the minimum.
The two radial drifts in \eqref{eq:scalar-optimization} are different:
\begin{equation}\label{eq:distinct-drifts}
 \delta_2=\frac{t(2+\rho)+2}{4},\qquad
 \delta_1=\frac{(1-2t)(2+\rho)}4.
\end{equation}
In particular
\[
 \delta_2(t_c)=\frac{4+\rho}{6},\qquad
 \delta_1(t_c)=\frac{2-\rho}{12}.
\]
The optimized coefficients, including these drift corrections, are
\begin{align}
 c_{E2}&=t^2(-3/4-7\rho/16)+t(7/4+5\rho/4)-1-7\rho/8,\nonumber\\
 c_{C2}&=t^2(-3/4-9\rho/16)+t(2+5\rho/4)-5/4-3\rho/4,\nonumber\\
 c_{R1}&=-\rho t^2/4+(1/2+3\rho/4)t-5/4-17\rho/16.
 \label{eq:optimized-coefficients}
\end{align}
At \(t_c<1/2\), the \(w_\eps\) ray is preferred to the axis ray and
\[
 c_{R1}-c_{E2}=-5/12-9\rho/16<0,\qquad
 c_{R1}-c_{C2}=-1/6-107\rho/144<0.
\]
Consequently \(V=W=R_1\) for small positive \(\eps\) at \(t=t_c\).
For \(\tau<t<t_c\), subtraction in \eqref{eq:optimized-coefficients}
instead gives
\[
 c_{C2}-c_{E2}=\frac{(1-t)(t-\tau)}{4\rho}>0,
\]
proving the quadratic part of \eqref{eq:gap-classification}.

\subsection{The cubic lower boundary}
\label{sec:lower-transition}

At \(t=\tau\), orientation 1 is still excluded by its strict first-order
gap. Fractional linearity gives \(V=\min(E_2,C_2)\), \(W=C_2\).
It is important not to assert one sign of
\(\partial_\pi F_2\) on all of a fixed \(z\) interval at this parameter.
Instead, the two scalar minimizing sums share
\[
 z_E=T+\delta\eps+O(\eps^2),\qquad
 z_C=T+\delta\eps+O(\eps^2),\qquad
 \delta=\delta_2(\tau)=\frac{2+\rho}{4}.
\]
Set \(\widetilde z=T+\delta\eps\).
Evaluating either branch there changes its optimized value by
\(O(\eps^4)\): the displacement from its critical point is \(O(\eps^2)\),
the first derivative vanishes at that point, and second derivatives are
uniformly bounded.

At this common \(\widetilde z\), the last factor in
\eqref{eq:j2-product-derivative} is
\[
 [\tau+(1-2\tau)\eps]\widetilde z-1
   =[\tau\delta+(1-2\tau)T]\eps+O(\eps^2)
   =(5\rho/4-1)\eps+O(\eps^2).
\]
The remaining prefactor after removal of \(\eps^2\) tends to \(1\),
independently of \(\pi\). Uniformly across the product interval,
\[
 \partial_\pi F_2(\eps,\tau,\widetilde z,\pi)
      =(5\rho/4-1)\eps^3+O(\eps^4).
\]
Integrating from \(\widetilde z-1\) to \(\widetilde z^2/4\), whose width is
\((3-2\rho)/4+O(\eps)\), and restoring the two \(O(\eps^4)\) optimization
errors yields
\[
 C_2-E_2=
   \frac{(5\rho-4)(3-2\rho)}{16}\eps^3+O(\eps^4)
   =\frac{23\rho-32}{16}\eps^3+O(\eps^4)>0.
\]
Thus \(V=E_2\), and the lower endpoint belongs to the strict-gap region.
Together with the previous selections this proves
Theorem~\ref{thm:classification}.

\begin{remark}\label{rem:nonuniform}
The quadratic coefficient approaches \(13\rho/72-1/4>0\) as
\(t\uparrow t_c\), while the gap at \(t_c\) is eventually exactly zero.
At each fixed positive \(\eps\), both indices are continuous in \(t\):
nearby bodies compare multiplicatively, and scaling enclosures preserves
centeredness. Thus there is no contradiction with continuity.
The competing first-order terms differ by
\(O(\eps|t-t_c|)\), and their second-order terms by \(O(\eps^2)\);
an \(O(\eps)\) parameter layer is therefore compatible with the switch.
The fixed-\(t\) theorem does not determine that layer uniformly.
\end{remark}

\begin{remark}[Consistency with the preceding family]\label{rem:rescaling}
At \(t=9/20,\ \eps=20\sigma\), using \(\sigma\) for the earlier paper's
parameter, the generators in
\eqref{eq:family} become
\((1-9\sigma,1-20\sigma)\) and
\((-1+20\sigma,40\sigma)\). The first-order coefficient agrees as well:
\[
 20k_2(9/20)=\frac{9\rho-11}{2},
\]
matching the first-order coefficient in \cite{BarritzQuadraticGap}.
The gap coefficient satisfies
\[
 400\,\frac{(1-9/20)(9/20-\tau)}{4\rho}
       =\frac{319\rho}{8}-55,
\]
as in \cite{BarritzQuadraticGap}. The separate optimized second
coefficients also rescale to
\[
 400c_{E2}(9/20)=-\frac{583}{4}-\frac{2567\rho}{16},\qquad
 400c_{C2}(9/20)=-\frac{803}{4}-\frac{1929\rho}{16}.
\]
This comparison concerns the same fixed direction, not an additional
uniformity assertion.
\end{remark}

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\paragraph{Scope and further directions.}
The classification fixes $t\in\R$ before taking $\eps\downarrow0$.
It includes negative directions and both transition values, but supplies no
effective positive cutoff, uniform classification through either transition,
or classification of all optimizing polygons. Equality of $V$ and $W$ means
that a centered minimizer is available, not that every minimizer is centered.
The result concerns this displayed family, rather than arbitrary symmetric
octagons or a global planar extremum. Quantitative cutoffs and joint limits
in which $t$ approaches a transition with $\eps$ are separate questions.
The new mechanism is the moving-facet plateau reduction and exact centering
of the competing orientation; the cubic boundary is not obtained merely by
setting a quadratic coefficient equal to zero.

\paragraph{Research standard, status and verification.}
The author uses the AI Assisted Mathematical Research Public Release Standard
(AIM-R), the author's own published research and verification protocol,
version~2.6, editorial edition~2~\cite{AIMR}, with its organization and
readability companion~\cite{Readability}. The classification and its imported
premises retain candidate status. Their support consists of the written
geometric and analytic argument, adversarial AI component review, and exact
finite algebra and feasibility checks. Compact localization, the collar
estimates and continuous minimization are not mechanically certified.
The accompanying Public Research Assurance Record maps the claims,
dependencies, evidence and remaining assurance limits. The protocol is not
external accreditation or certification.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted substantively with proof development, programming and
exposition. ChatGPT (OpenAI) provided a conditional component review of the research
proof; Claude (Anthropic) reviewed the preceding manuscript conditionally on
the imported hexagon premises and independently reconstructed representative
steps in a fresh-context exposition assessment. The report identifies the
examined editions and checked editorial successor. Robert Barritz directed the work, commissioned
checks and review, and retains release and correction responsibility.
No qualified human mathematical examination is documented. The report
distinguishes correctness review, the fresh AI exposition assessment and
participating checks of the editorial successor. AI assessment is not evidence
of human mathematical understanding.

\paragraph{Tool and Computational Resource Disclosure.}
Python with SymPy checks exact rational identities and limiting sign
predicates. A separate standard-library implementation computes truncated
series in $\Q(\sqrt2)$ by direct line intersections. Embedded high-precision
Decimal scalar probes and exploratory local numerical searches are not proof
premises. Replaying the algebra requires neither a numerical solver,
accelerator, network nor external AI service. The report distinguishes exact
predicates, numerical diagnostics and the written continuous reasoning, and
records actual execution scope and resource use.

\paragraph{Reproducibility and supporting material.}
The article is accompanied by
\begin{quote}\footnotesize
\nolinkurl{PLANAR_L_SLICE_SUPPORT_V1_20261102.zip}\\
\nolinkurl{report/PLANAR_L_SLICE_VERIFICATION_REPORT_V1_20261102.pdf}.
\end{quote}
The archive's \texttt{README.md} and \texttt{verify\_support.py} separate
integrity checking from the exact finite replay. It contains the mathematical
sources, exact dependency articles, received review and assurance record.
The report separates reviewer-reported computations from checks reproduced
locally. Hashes establish identity, not mathematical correctness.

\paragraph{Reuse and declarations.}
Original text, code and data are offered under CC0~1.0 Universal. Cited works
and software retain their applicable rights.

\paragraph{Corrections.}
Reports may be submitted at \url{https://tally.so/r/XxVr7O}, identifying the
edition and affected statement. Robert Barritz retains correction
responsibility. Released editions will be preserved, with substantive
corrections linked to the versions they affect under the response process
recorded in the support.

\end{document}